\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{034}
\newcommand{\PLversion}{1.0.1}
\hypersetup{
  pdftitle={PSPACE-Hardness of Chomp on Numerical Semigroups},
  pdfauthor={Troy Valiyaparampil},
  pdfsubject={A polynomial reduction from Node Kayles to the unrestricted winner problem for Chomp on numerical semigroups given by explicit gap tables.},
  pdfkeywords={Chomp, numerical semigroups, Node Kayles, PSPACE-hardness, MSC 91A46, 20M14, 68Q17}}
\newcommand{\NN}{\mathbb N}
\newcommand{\Ap}{\operatorname{Ap}}
\newcommand{\edim}{\operatorname{edim}}
\newcommand{\stype}{\operatorname{type}}
\newcommand{\LLP}{\mathsf{P}}
\newcommand{\WWN}{\mathsf{N}}
\newcommand{\bandA}{\mathcal A}
\newcommand{\bandB}{\mathcal B}
\newcommand{\hits}{\rightarrow}
\newcommand{\miss}{\nrightarrow}
\title{PSPACE-Hardness of Chomp\\on Numerical Semigroups}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Deciding the winner of Chomp on a numerical semigroup given by
its full gap table is PSPACE-hard. We reduce Node Kayles to this
problem. The first player wins on the graph exactly when some opening
wins on the semigroup, and exactly when its least positive element
\(m\) wins. The construction writes the entire table in polynomial
time, with \(m\) even and conductor strictly between \(m\) and \(2m\).
A two-level game encodes the graph after the opening \(m\).
To handle other openings we pair the infinite tail and omit one
offset per block of four rows. The omission lets the second player
control the parity of the extra upper points left in play.
Lean verifies the winner equivalences and polynomial bounds on table
length and construction cost. The hardness conclusion uses Schaefer's
theorem on Node Kayles.
\end{abstract}
\PLsubjects{Chomp, numerical semigroups, Node Kayles, PSPACE-hardness}{91A46, 20M14, 68Q17}

\section{The winner problem}

A numerical semigroup \(S\) is a cofinite subset of
\(\NN=\{0,1,\ldots\}\) containing zero and closed under addition.
Its \emph{multiplicity} \(m\) is its least positive member and its
\emph{conductor} \(c\) is the least integer with \([c,\infty)\subseteq S\).
All intervals here are integer intervals. In Chomp, players alternate
choosing a surviving \(x\in S\) and erasing all survivors in \(x+S\),
using the original \(S\) throughout. Whoever takes zero loses.
We omit zero from play, so a player with no move loses. A positive
opening \(x\) removes every integer from \(x+c\) on.

Garc\'ia-Marco and Knauer \cite[Theorem~6.5 and p.~393]{gmk} prove
decidability and ask for the complexity of deciding who wins.
We take as input a \emph{gap table}, a word whose bit at \(j\), starting
at zero, is 1 exactly when \(j\notin S\). Every integer beyond the word
belongs to \(S\). We charge for every bit. In the source game, Node Kayles,
a move selects a remaining vertex of an undirected graph and deletes it
and all its neighbors. The player with no move loses.

\begin{theorem}\label{thm:main}
Let \(G\) be an undirected graph given by a list of \(n\) vertices
and \(e\) pairs of distinct endpoints. Set
\[
\begin{aligned}
 k&=n+10e, & t&=(k+1)^2+(k\bmod 2)+10,\\
 N&=100(4t+k+17), & J&=50\cdot65536\big((4N+4)^{52}+1\big).
\end{aligned}
\]
For every even \(m\ge80J\) the construction below gives a gap table
of length \(c=m+54J\) for a numerical semigroup of multiplicity \(m\)
and conductor \(c<2m\). The first player wins Node Kayles on \(G\)
if and only if opening at \(m\) wins Chomp, equivalently if and only
if some positive opening wins Chomp.

For \(m=80J\) the table has \(134J\) bits, bounded by a polynomial of
degree \(104\) in \(n+e+1\), and is computable in polynomial time.
\end{theorem}

\paragraph{Complexity consequence.}
Node Kayles is PSPACE-complete for explicit graphs
\cite[Theorem~3.2, pp.~186, 196, 224]{schaefer}.
Taking \(m=80J\) in Theorem~\ref{thm:main} gives a polynomial-time
many-one reduction. Deciding whether any opening wins and deciding
whether \(m\) wins are both PSPACE-hard, even for tables of length
\(c\) with \(m\) even and \(m<c<2m\). A PSPACE upper bound for
unrestricted play remains open.

\paragraph{Why a prescribed opening is insufficient.}

Write \(x\le_S y\) if \(y-x\in S\). After opening at \(x>0\),
restoring zero gives the Ap\'ery set
\[
        \Ap(S,x)=S\setminus(x+S).
\]
It contains just the least member of each residue class modulo \(x\).
Indeed, every class meets \(S\), and one may add any multiple of \(x\)
to its least member. Thus there are precisely \(x-1\) safe points.
We write \(\LLP\) for a position losing for the player to move
and \(\WWN\) for a winning one.

\begin{example}\label{ex:seven}
The table \texttt{0111001} describes
\(S=\{0,4,5\}\cup[7,\infty)\).
Figure~\ref{fig:small} gives two remainders. Opening at 4 loses,
since the opponent can take 10 and leave two incomparable points.
Opening at 5 wins. After the opponent takes 4 or 7, take 7 or 4,
respectively. After 8 take 11, and after 11 take 8.
In the last two cases the two incomparable points 4 and 7 remain.
\end{example}

\begin{figure}[htb]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(340,72)
\put(43,60){\makebox(0,0){\(10\)}}
\put(43,50){\line(0,-1){19}}
\put(43,22){\makebox(0,0){\(5\)}}
\put(103,22){\makebox(0,0){\(7\)}}
\put(73,2){\makebox(0,0){\small After 4 \(\;(\WWN)\)}}
\put(221,60){\makebox(0,0){\(8\)}}
\put(281,60){\makebox(0,0){\(11\)}}
\put(221,50){\line(0,-1){19}}
\put(281,50){\line(0,-1){19}}
\put(234,30){\line(5,3){35}}
\put(221,22){\makebox(0,0){\(4\)}}
\put(281,22){\makebox(0,0){\(7\)}}
\put(251,2){\makebox(0,0){\small After 5 \(\;(\LLP)\)}}
\end{picture}
\caption{Safe survivors in Example~\ref{ex:seven}. A move erases the
chosen point and everything above it. In the right diagram
\(11-4=7\in S\), whereas \(8-7=1\notin S\).}\label{fig:small}
\end{figure}

\paragraph{Proof plan.}
We first encode the graph on a finite board \(X\) in
Sections~\ref{sec:coins} and~\ref{sec:finite}.
The order on \(X\) has two levels, so it is enough to prescribe which
lower points erase which upper points. An extra forced move reverses
the outcome of Node Kayles. We arrange a further property essential to
the converse. If \(X\) is winning, removing any one isolated point
leaves a losing position.

Section~\ref{sec:labels} realizes \(X\) as the safe part of \(\Ap(S,m)\).
An order relation from \(v\) to \(y\) forces \(y-v\) to be present as
well. We build these partners into \(X\) from the outset.
Finally, in a losing graph instance, Section~\ref{sec:strategy}
gives a second-player strategy even for arbitrarily large openings.
Consecutive pairs suffice above a cutoff. Below it, the strategy must control the
additional upper points that \(m\) would have erased. Sections~\ref{sec:omit}
and~\ref{sec:choice} give the two arithmetic arguments that make this
possible.

\section{Related work}

Garc\'ia-Marco and Knauer \cite[\S\S2, 6, 8]{gmk} use Ap\'ery sets
and bound the first winning move when one exists. See also Galv\'an
Mart\'in \cite[\S3.4, Theorem~3.31, pp.~39--42]{galvan}. We address the complexity
question in \cite[\S8, p.~393]{gmk} for explicit gap tables.
Earlier work on interval generators settles the twenty-two cases
in their Table~1 \cite{examples} and disproves their Conjecture~8.1
at offset six \cite{counterexample}. Our reduction imposes no
interval hypothesis.

Grier \cite{grier} reduced Node Kayles to finite poset games.
Hashimoto \cite[Theorem~2 and \S3, pp.~4--9]{hashimoto} proved hardness for
finite two-level poset games using Avoid True. Hashimoto's use of
auxiliary positions with controlled game values motivates the finite
construction below. For numerical semigroups the order must come from
addition and the first player can choose among infinitely many
openings. Neither requirement follows from a finite-poset reduction.
Our intermediate coin game uses the undirected form of Shelton's
Take Turn \cite{shelton}. Shelton's hardness theorem
\cite[Theorem~13]{shelton} concerns directed graphs.

\section{Encoding the graph by parity}\label{sec:coins}

A coin is lit or dark. A move spends a lit coin, removing it and
reversing the status of every remaining neighbor. The links are
undirected. Dark coins stay in play. A player with no lit coin loses.

\begin{lemma}\label{lem:coins}
From \(G\) one can form a game of \(k=n+10e\) coins with the same
winner as Node Kayles on \(G\).
\end{lemma}

\begin{proof}
Give each vertex a lit coin. No two vertex coins are linked.
For each edge make two challenge coins, numbered 0 and 1, of which
only 0 is lit. Over all edges the challenges of each number form a
clique. Link each challenge to every vertex coin.

For each challenge and each endpoint \(v\) of its edge, make a pair
\(r_v,t_v\) of dark checkers. The four checkers of this challenge form
a clique and are linked to the challenge. Link \(r_v\) to vertex \(v\).
There are no further links. In particular \(t_v\) has no vertex
neighbor. These rules add two challenges and eight checkers per edge.

Consider a sequence of vertex moves, possibly interspersed with
the removal of complete checker pairs at spent vertices. All
unspent vertices remain lit. At each edge the lit challenge has number
equal to the parity of the number of spent vertices. Each surviving
pair at a spent vertex has \(r_v\) lit and \(t_v\) dark. Both checkers
at an unspent vertex are dark. If a lit checker is played now, answer
by its mate, which has just lit up. Outside this pair their only
different neighbor was the spent vertex. The exchange therefore
restores the status of every surviving coin.

Playing a lit challenge darkens all remaining vertices and all other
lit challenges. Suppose first that both endpoints have been spent.
At each surviving pair of a spent vertex, exactly one checker is lit,
even if the challenge just reversed both. There are no other lights.
Answer each checker by its mate as before. This wins for the challenger.

If an endpoint \(v\) is unspent, its two checkers at the challenge
have both just lit up. Answer with \(t_v\). This darkens \(r_v\)
and, if the other endpoint is unspent, both its checkers for that challenge.
Every surviving pair at a spent vertex still has one light.
The same mate strategy now wins for the respondent.

The selected vertices in Node Kayles must form an independent set.
As soon as a vertex move violates independence, the opponent can win
by challenging an edge with both ends spent. At an independent prefix
every challenge loses. Induct on the number of remaining coins at
such prefixes. A legal winning vertex move in Node Kayles gives a win
in the coin game by induction. From a losing prefix, a legal vertex
move gives the opponent a win, an illegal one loses to a challenge,
and a checker move loses to the mate reply and induction at the same
vertex set. This includes the case of no legal vertex move.
\end{proof}

\subsection{A forced first move}

Index the vertex coins first, starting at zero. For edge \(j\) give its
challenges indices \(n+10j\) and \(n+10j+5\), each followed by its four
checkers in endpoint order, \(r\) before \(t\). Either order of the
two endpoints works. Even if an edge is listed twice, each copy tests
the same forbidden pair and the proof of Lemma~\ref{lem:coins} applies.

Adjoin a participant \(F\), the switch, with index \(k\). The other
participants are the \(k\) coins. Make an odd number of slots,
\[
                  u=(k+1)^2+(k\bmod 2).
\]
Use a square of slots indexed by
\(0,\ldots,k\) in row-major order, with a final empty slot if \(k\)
is odd. A slot contains at most two participants.
For \(i<j<k\) put \(i,j\) in \((i,j)\) precisely when they are
linked. Put \(i,F\) in \((i,k)\) precisely when coin \(i\) starts lit.

For each \(0\le i\le k\), put \(i\) alone in \((i,i)\) if needed to
make the number of slots containing \(i\) odd for a coin and even
for \(F\). Keep all empty slots.

A move spends a remaining participant and removes every surviving
slot containing it, subject to leaving an odd number of slots.
Equivalently, the current number of incidences at that participant
must be even. Initially only \(F\) can move. After \(F\) the playable
coins are exactly those initially lit. Spending a coin reverses the
parity at each remaining neighbor. Their unique shared slot could not
have been erased by a third coin. Thus after the forced move the game
is exactly that of Lemma~\ref{lem:coins}. A participant incident to
no remaining slots can still be spent.

\begin{example}\label{ex:one}
For one vertex and no edges the slots in order are
\[
        \varnothing,\quad\{0,F\},\quad\varnothing,\quad
        \{F\},\quad\varnothing .
\]
The diagonal at \(F\) is needed. The switch move leaves three empty
slots and coin 0, which can move despite having no incidences.
The first player loses this game and wins the graph game.
For the graph on no vertices there is just one empty slot and the
single move \(F\), reversing the two outcomes.
\end{example}

\section{A two-level board}\label{sec:finite}

Consider a finite downward-closed subset of a numerical semigroup
in the order \(\le_S\), with zero omitted from play.
An \emph{atom} of \(S\) is a positive member that cannot be written
as a sum of two positive members. Call the surviving atoms
\emph{rows}. The other positive points, called \emph{targets},
will be pairwise incomparable.
Section~\ref{sec:labels} verifies these properties for our board.
A row \emph{hits} the targets above it.
Playing a row removes it and all targets it hits. Playing a target
removes only that target. The \emph{support} of a set of targets
consists of the rows hitting at least one of them. Counts of rows
always include isolated rows.

\begin{lemma}[Common row]\label{lem:common}
If one row hits every target, the position is \(\LLP\) exactly when
the numbers of rows and targets are both even. The same criterion
holds when there are no targets.
\end{lemma}

\begin{proof}
With no targets only the row parity matters. With targets and an odd
number of rows, play the common row. With an even number of rows and
an odd number of targets, play a target. Both moves give two even
counts. From two even counts every move changes at least one parity.
Whenever targets survive, the common row remains. Induction gives
the result.
\end{proof}

\subsection{The incidence list}

Make a target for each slot, forming a set \(C\), and one further
target forming \(D=\{9\}\). Add nine auxiliary targets
\[
 Y=K\cup A\cup B,\qquad K=\{0\},\quad
 A=\{1,2,3\},\quad B=\{4,5,6,7,8\}.
\]
We call \(C,D,K\) the central groups and \(A,B\) the two sides.
The slots have indices \(10,\ldots,9+u\), giving \(t=u+10\)
targets in all. Start with one row for each participant, hitting
just its slots. If \(k\) is even add a row hitting just \(D\).
Take two copies of each type in Table~\ref{tab:raw}.

\begin{table}[htb]
\centering
\caption{Fixed row types. Each entry in the right column specifies one
type, in order. A letter includes the whole group. A digit string
includes one target per digit.}\label{tab:raw}
\smallskip
\begin{tabular}{@{}ll@{}}
\hline
Types & Targets hit \\
\hline
\(0,1\) & \(C\), \(D\) \\
\(2,3\) & \(CDKA\), \(CDKB\) \\
\(4,\ldots,10\) & \(CD01,\ CD03,\ CD04,\ CD06,\ CD0678,\ CD0458,\ CD0457\) \\
\(11,12\) & \(CD23,\ CD12\) \\
\(13,14,15\) & \(CA,\ DA,\ KA\) \\
\(16,17,18\) & \(CB,\ DB,\ KB\) \\
\hline
\end{tabular}
\end{table}

Add two \emph{panels}, \(A\) of type 2 and \(B\) of type 3. Each has
five families of \(3t+16\) four-row blocks, as explained in
Section~\ref{sec:choice}. Call all rows so far \emph{raw}.

For each raw incidence add one \emph{private} row hitting only
that target. Add a further private row, a \emph{center}, at each of
\(3,6,7,8\), at \(D\) if \(k\) is even, and at each one-participant
slot. Complete \(X\) with the positive even number of extra isolates
supplied in Section~\ref{sec:labels}.
The private rows will realize the complementary summands in the
semigroup. The centers correct the resulting parities.

The raw row count is even because the extra \(D\) row is
present exactly when the \(k+1\) participant rows are odd in number.
At every slot and at \(D\), the number of private rows including
centers is even. For any \(I\subseteq Y\),
\begin{equation}\label{eq:support}
     |\operatorname{supp}(I)|\equiv |I\cap\{3,6,7,8\}|\pmod 2 .
\end{equation}
Away from those centers all rows meeting \(Y\) come in identical
pairs. In particular the support of \(Y\) and the total row count are
even. Every target has private rows, and no row meets both sides.

\subsection{Protecting the nine auxiliary targets}

While all of \(Y\) remains, so does its entire support. Write \(M\)
for the current row count and \(c_0,d_0\) for the surviving counts
in \(C,D\).

\begin{lemma}\label{lem:protect}
Suppose \(Y\) is intact. If \(M\) is even or \(c_0,d_0\) are both
odd, every move removing a target of \(Y\) leaves \(\WWN\).
\end{lemma}

\begin{proof}
First suppose that the targets split into two groups with disjoint
supports and that each nonempty group has a common row.
If at least one group has even size, the position is \(\LLP\)
exactly when the two sizes and the total row count are all even.
Indeed, a move from three even counts changes at least one parity
and leaves one group even. Conversely, if one group is odd, take a
target there when the row count is even and its common row otherwise.
With both groups even and the row count odd, clear a nonempty group
or take an isolate if neither group remains. Induction applies since
the common row persists whenever any target of its group survives.

We need two further cases with both groups odd and an even number
of isolated rows. In either case answer an isolate with an isolate.
\begin{enumerate}
\item Suppose every supporting row hits an odd number of targets
in its group. The position is \(\LLP\). Every move other than an
isolate leaves one group even and the other odd, hence \(\WWN\)
by the preceding test.
\item Suppose both groups are triples and in each a row move can
leave a singleton of either support parity. Again the position is
\(\LLP\). A move making a group even leaves \(\WWN\).
The only other nonisolated move is a row cut leaving a singleton.
Cut the other triple down to a singleton too. Choose the second
support size so that the sum of the two sizes agrees in parity
with the remaining row count. The supports are disjoint, so the
number of isolates is even. The first case applies.
\end{enumerate}

If a target or private row removes one point of \(Y\), play the row
in Table~\ref{tab:replies}. Here \(r\) is the parity of the row count
\emph{after} this reply.

Every indicated row clears \(C,D\) and
is available since it meets a surviving target. After the reply,
each group of surviving auxiliary targets still has its original
support.

\begin{table}[htb]
\centering
\caption{Reply after a single auxiliary loss. A digit string denotes
the row \(CD\) followed by those digits in Table~\ref{tab:raw}.}
\label{tab:replies}
\smallskip
\begin{tabular}{@{}lcc@{}}
\hline
Point lost & \(r=0\) & \(r=1\) \\
\hline
0 & \(12\) & \(23\) \\
1 or 2 & \(B\) panel & \(03\) \\
3 & \(B\) panel & \(01\) \\
4 or 5 & \(A\) panel & \(06\) \\
6, 7 or 8 & \(A\) panel & \(04\) \\
\hline
\end{tabular}
\end{table}

A panel reply leaves even counts with a common row.
In the remaining cases \(K\) is gone and the sides have disjoint
supports. Each row meeting full \(B\) hits one, three or five
points of it. After 0 falls, the indicated reply leaves one point
of \(A\) and all of \(B\). Their support parities sum to \(r\)
modulo 2 by~\eqref{eq:support}. This leaves an even number of
isolates, so case 1 gives \(\LLP\).
After a loss in \(A\) with \(r=1\), the reply leaves a singleton of
even support and full \(B\) of odd support, again giving \(\LLP\).

After a loss in \(B\) with \(r=1\), the reply leaves full \(A\) and
a triple in \(B\) with one of \(4,5\) and two of \(6,7,8\). Their
support parities are 1 and 0, respectively. We apply case 2.
In \(A\), the rows \(23,12\) can leave 1 or 3. In the other triple
the row \(0678\) retains the point from \(4,5\), and one of \(0458,0457\)
retains a single point from \(6,7,8\). For example, losing 6 calls for
\(04\), leaving \(A\) and \(\{5,7,8\}\). In the latter triple
\(0678\) retains 5 and \(0458\) retains 7. The isolates again have even
cardinality.

There remain attacks by the raw rows meeting \(Y\).
\begin{itemize}
\item Types 4 through 10 remove \(C,D,K\) and leave an even number of
targets on one side and the full opposite side. A side with targets
has a common row. The group sizes have opposite parity, so the
first test gives \(\WWN\).
\item Type 11 or 12 leaves \(K\), one point of \(A\) and all of \(B\).
Remove 0 or a private row under 0, choosing the alternative making
the remaining row count agree in parity with the combined support
of the two sides. Case 1 now applies.
\item A panel row, type 2 or 3, or a type from 13 through 18 leaves
all surviving targets covered by one row of the opposite panel.
If \(M\) was even, the remaining row count is odd. If \(c_0,d_0\)
were both odd, the remaining target count is odd. A panel row or
a row of type 2 or 3 leaves one whole side. A type from 13 through
18 leaves one whole side and two odd central groups, since \(K\)
is a singleton. In either case Lemma~\ref{lem:common} applies.
\end{itemize}
This proves the assertion for all attacks on \(Y\).
\end{proof}

\begin{lemma}\label{lem:even}
If \(Y\) is intact and at least one of \(c_0,d_0\) is even, the
position is \(\LLP\) exactly when \(M,c_0,d_0\) are all even.
\end{lemma}

\begin{proof}
Proceed by induction on the remaining points. For opposite parities
of \(c_0,d_0\), take a target of the odd group if \(M\) is even,
and a row clearing just that group if \(M\) is odd. The pure rows
of types 0 and 1 remain available whenever their groups are nonempty.
If both groups have even size and \(M\) is odd, clear one nonempty
group by a pure row. If both are empty, an isolate exists since
the support of \(Y\) is even. These moves all give three even counts.
From three even counts a move touching \(Y\) fails by
Lemma~\ref{lem:protect}. Every other move changes a required parity
and leaves at least one group even, since no row avoiding \(Y\)
hits both groups. Apply induction.
\end{proof}

\subsection{The outcome on the full board}

\begin{lemma}\label{lem:spare}
If the first player wins on \(G\), then \(X\) is \(\LLP\).
Otherwise \(X\) is \(\WWN\), and removing any one isolated row of
\(X\) leaves \(\LLP\).
\end{lemma}

\begin{proof}
Consider positions reached while keeping \(Y\) intact and both
\(c_0,d_0\) odd. A move touching \(Y\) leaves \(\WWN\) by
Lemma~\ref{lem:protect}. No move avoiding \(Y\) hits both \(C\)
and \(D\). If it makes one count even, the other stays odd, so
Lemma~\ref{lem:even} gives \(\WWN\).
The remaining moves are exactly the participant moves preserving
odd slot count and the moves at isolated nonparticipant rows.
In particular, participants of degree zero still count as
participants. Pure rows for \(C,D\) cannot be spent while retaining
the two odd counts.

Compare with the slot game together with the currently isolated
nonparticipants as independent moves. Whenever a participant erases
a slot, its private rows become isolated together, in even number.
None could have been spent while the slot survived. These are the
only new nonparticipant isolates, since each other nonparticipant
row still meets \(Y\) or a whole nonempty central group.
The two games have the same outcome by induction on the size of
the board. Options excluded from the comparison all leave \(\WWN\).
The others agree in outcome with their counterparts by induction,
since the new isolates can be paired. In a winning strategy on the
rest of the board one can answer each move on such an isolate with
its mate. The same pairing preserves a losing position.

At the start the extra isolated rows cancel in pairs.
Without them the comparison game has only the switch move, followed
by the coin game. It is therefore \(\LLP\) if the graph wins.
If the graph loses, that sole move leaves \(\LLP\), so \(X\)
is \(\WWN\). After removing one extra isolate, cancel pairs until
one remains. Whichever of the switch and this isolate is played,
reply with the other, leaving the losing coin game. This proves
the assertion for removal of an extra isolate.
All isolated rows are interchangeable as points of \(X\), even if
one of them represents a participant.
\end{proof}

\section{Realizing the incidences by sums}\label{sec:labels}

For every intended relation \(v<_S y\) we need a partner \(v'\)
with \(v+v'=y\). We shall use one independent coordinate per target,
one for each of the raw rows apart from specified shifts, and one
more per block. Short sums of these coordinates will have no accidental
equalities. This permits us both to prescribe the exact incidences of
\(X\) and to control the upper points outside \(X\).

\subsection{Coordinates}

Let \(N,J\) be as in Theorem~\ref{thm:main} and put
\[
 f(j)=(4j+4)^{52},\qquad R_* = 65536(f(N)+1),\qquad J=50R_*.
\]
Choose integers \(\alpha_j\in[f(j),f(j+1))\), \(0\le j<N\), so
that equal sums of at most 24 of them on each side, with repetitions,
have the same multiset of indices. To do so, consider at stage \(j\)
all ordered pairs of words of length at most 24 on \(0,\ldots,j\).
There are at most \((j+2)^{48}\) pairs, by padding with a blank
symbol. An equality with different counts of \(j\) rules out at
most one choice, and equal counts reduce to the previous stage.
There is room since
\[
       f(j+1)-f(j)>(j+2)^{48}.
\]
For instance, factor the difference of the two 52nd powers and keep
the term \(4(4j+8)^{51}\). Section~\ref{sec:algorithm} fixes the
choice uniquely, including the rounding convention.

Use the coordinate \(bR_*+1024\alpha_j\) at level \(b\), with a
different index \(j\) for each independent symbol. Give target \(i\)
a half-value \(c_i\) at level 50 and write
\[
          T_i=2c_i,\qquad T=\{T_i:0\le i<t\}.
\]
Give each raw row outside the panels a coordinate at level 51, except
the second copy of type 18, at level 52. This last label, denoted by
\(g\), will be the largest row label.

The five families in each panel have widths \(10,12,14,16,18\).
For a block \(h\) of width \(w\), choose independent coordinates
\(p_h,q_h\) at level 51 and \(\xi_h\) at level 150. Use the following
four raw row labels in the block,
\begin{equation}\label{eq:block}
                p_h,\quad p_h+w,\quad q_h,\quad q_h+w .
\end{equation}
Choose the indices in increasing pairs so that \(p_h+w<q_h\)
and, at fixed panel and width, the closed intervals
\([p_h,q_h+w]\) of the blocks are disjoint.
Table~\ref{tab:indices} below gives explicit indices.

Let \(E\) comprise all raw row labels \(v\), their complements
\(T_i-v\) for each target \(i\) hit by the row, and \(c_i\) for
each target with a center. The complements and centers are precisely
the labels for the private rows. The extra isolates will come from
the semigroup itself. Write \(E+E=\{v+v':v,v'\in E\}\), allowing
equal summands. Form
\begin{equation}\label{eq:W}
 W=\big((E+E)\setminus T\big)
       \ \cup\ \bigcup_h\{\xi_h-v:v\in E,\ v\ne p_h\}.
\end{equation}
The second part omits one entry per block. It has no effect on the
incidence list after opening at \(m\). Its purpose is to control
the parity of other upper points when \(m\) has yet to be played.

\subsection{Reading equalities}

Put \(L=24J\) and \(d=54J\). Define the offset set \(R\) and the
semigroup by
\begin{equation}\label{eq:S}
\begin{aligned}
 R&=\{0\}\cup(L+E)\cup(2L+W)\cup[d,\infty),\\
 S&=\{0\}\cup(m+R),\qquad m\text{ even},\quad m\ge80J .
\end{aligned}
\end{equation}
We call \(L+E\) and \(2L+W\) the first and second bands.
Their locations are chosen so that two first-band offsets sum below
\(d\), whereas a second-band offset plus any nonzero offset reaches
the dense interval. We also leave room below \(m\) for the cutoff
\(d+L+g\) used in Section~\ref{sec:strategy}.

Each label in \(E\) expands into at most three signed coordinates,
counting multiplicity, and a possible signed width.
An offset below \(d\), including a temporarily restored omission
\(2L+\xi_h-p_h\), uses at most six coordinates apart from a multiple
of \(R_*\). To compare two sums of two such offsets takes at most
24 coordinate occurrences in total. Comparing two sums of three
labels takes at most 18. We also allow an error of magnitude at most
18 in comparing two sums of two labels.

In all these comparisons the total contribution from the \(\alpha_j\)
in the difference has absolute value at most \(24\cdot1024 f(N)\).
Even including widths and the allowed error this is less than \(R_*\).
Thus the level multiples of \(R_*\) must agree. The sum of the
signed widths and the error has absolute value at most
\(24\cdot18+18<1024\). It vanishes modulo 1024, hence exactly.
Moving the negative \(\alpha_j\) across and applying the short-sum
property gives equality of the signed multiplicity of every
independent coordinate. In particular, an exact equality survives
either of the following operations.
\begin{itemize}
\item Assign arbitrary integer weights to the independent symbols,
giving zero weight to widths and to the separate multiples of \(R_*\).
\item Interchange \(p_h,q_h\) for a block while keeping the widths
fixed.
\end{itemize}

Here are the resulting size and incidence facts.
\begin{enumerate}
\item The raw labels lie in \([51R_*,53R_*)\), and the half-values
in \([50R_*,51R_*)\). Since \(1024\alpha_j<R_*/64\),
the level-52 label \(g\) exceeds the other labels, including all
complements. We have
\begin{equation}\label{eq:ranges}
      E\subset (0.9J,1.1J),\qquad
      T\cup W\cup\{\xi_h-p_h:h\text{ a block}\}\subset(1.8J,2.2J).
\end{equation}
All entries of \(R\) below \(d\) are even.
\item Distinct rows have labels at least 10 apart. Before adding
widths, different coordinate expressions differ by at least 1024,
since \(R_*\) is divisible by 1024 and the short-sum property
detects equality. The only repeated expressions come from two
rows a width apart in one block, or their complements at the
same target. Their distance is exactly that width.
\item The only pairs in \(E\) summing to \(T_i\) are a raw label
and its complement at \(i\), or the center at \(i\) used twice.
Indeed the half-coordinate at \(i\) must occur twice. In the
complement case both the subtracted raw coordinate and the width
must cancel. In particular every \(T_i\) occurs, by the raw
incidences.
\item The fresh coordinate in \(\xi_h-v\) rules out equality with any
target or ordinary pair sum. Equality with another such difference
forces the same block and then the same label. Consequently
\(\xi_h-p_h\notin W\), even after all other blocks are included.
\end{enumerate}

\subsection{The remainder at the multiplicity}

Since \(m+d<2m\), the sum of two positive members of \(S\) belongs
to \(S\). Its multiplicity is \(m\) and its conductor is exactly
\(m+d\), since \(d-1\) is odd and absent from \(R\).
The sums of two positive members, which we call composites,
are the \(2m+s\) for \(s\in R+R\).
By~\eqref{eq:W} and~\eqref{eq:ranges},
\begin{equation}\label{eq:missing}
                     (R+R)\setminus R=2L+T .
\end{equation}
Indeed, apart from adding zero, only two first-band offsets can sum
to less than \(d\). All their sums except the target sums lie in \(R\).

The composite survivors of \(m\) are therefore precisely
\[
                      y_i=2m+2L+T_i\qquad(0\le i<t).
\]
Each lies below \(3m\), so both summands in any decomposition
into two positive members must be atoms. The two offsets must be
in the first band. The pair-sum calculation therefore gives exactly
the \(m+L+v\) with \(v\in E\) incident at \(i\) as its positive
strict predecessors.
For example, a participant label \(v\) and its private partner at
slot \(i\) give
\[
    (m+L+v)+(m+L+T_i-v)=y_i .
\]
For the one-vertex graph in Example~\ref{ex:one}, slot \((1,1)\)
has index 13 among the targets. Under \(y_{13}\) the switch has
such a partner, and \(m+L+c_{13}\) is its own partner. These are
exactly the two ways in which a prescribed incidence arises.

All atoms except \(m\) survive. Since there are \(m-1\) safe points,
the board has \(m-1-t\) rows. Those without labels are isolated.
Their number \(m-1-t-|E|\) is positive. Indeed, \(E\) and \(T\)
both lie in \((0,2.2J)\) by~\eqref{eq:ranges}, so the coarse bounds
\(|E|,t\le6J\) suffice. The number is even since \(m,|E|\) are even
and \(t\) is odd. This identifies the board with \(X\). By
Lemma~\ref{lem:spare}, \(m\) wins exactly when the graph wins.

\section{The defense against arbitrary openings}\label{sec:strategy}

It remains to prove that when the graph loses, every opening in
\(S\) loses. Fix such a graph. By Lemma~\ref{lem:spare}, \(X\) is
\(\WWN\) and removing an isolate gives \(\LLP\).
The main issue is play while \(m\) is still present, when there
are more composites than the \(t\) targets of \(X\).

\subsection{The first move below the cutoff}

Put
\[
             H=d+L+g,\qquad Z=2m+H .
\]
We have \(H<79.1J<m\). Every member at least \(2m+d\) splits off
\(m\), so all atoms lie below \(Z\). Call the atoms \(m+L+v\)
for \(v\in E\) the \emph{labelled rows}. By~\eqref{eq:missing}
the composites below \(Z\) consist of the targets \(y_i\) and the
\emph{extra composites}
\begin{equation}\label{eq:extra}
                 2m+s,\qquad s\in R,\quad 0\le s<H .
\end{equation}
The latter are exactly the composites below \(Z\) erased by \(m\).
No two distinct composites below \(Z\) are comparable, since their
difference in absolute value is less than \(m\).

Pair the interval \([Z,\infty)\) consecutively starting at \(Z\).
Until the first move below \(Z\), answer each move by its mate.
The two are incomparable since \(1\notin S\). For a pair whose
first element is \(a\), the union of the two erased translates is
\[
                         a+\big(S\cup(1+S)\big).
\]
Below the even conductor \(m+d\) all elements of \(S\) are even.
From the conductor on, all integers belong to \(S\). The displayed
union thus consists of whole pairs, so each mate remains available.
Play becomes finite after the first move and the region below \(Z\)
is untouched by these exchanges. Every move at \(m\) or a labelled
row clears all remaining points at least \(Z\), since
\(Z-(m+L+g)=m+d\).

We need two facts about the lower region. Call the panel rows and
the copies of types 13 through 18 \emph{responders}. Each clears one
whole side, \(A\) or \(B\).
\begin{lemma}[Omission]\label{lem:omit}
For every composite below \(Z\) there is a responder that misses it.
\end{lemma}
\begin{lemma}[Parity choice]\label{lem:choice}
List one labelled row and at most three further atoms other than
\(m\). Erase their translates and also delete individually at most
\(t+1\) extra composites. In each panel there are two unused rows
that leave opposite parities of the number of extra composites
when played. The same holds with any individual target deletions.
\end{lemma}

These statements concern the union of the indicated deletions,
so their order is immaterial. We prove the lemmas in
Sections~\ref{sec:omit} and~\ref{sec:choice}, respectively.
First we show how little freedom in the replies suffices.

\subsection{A position reached in either order}

Consider one labelled row and one composite below \(Z\) missed by it.
They can be played in either order. The row clears the tail.
Below \(Z\) the composite erases only itself, since the composites
there are incomparable and none lies below an atom.
After both moves the following two parity conditions hold.
\begin{enumerate}
\item The remaining number of atoms is even. Originally there were
\(m-t\) atoms including \(m\), and one was removed.
\item The numbers of remaining targets and extra composites have
the same parity. Put the labelled row first. Its label gives an
even opening \(x=m+L+v\), so \(\Ap(S,x)\) has an odd number
\(x-1\) of safe points. The missed composite removes one more.
Subtract the even number of remaining atoms.
\end{enumerate}
The same count holds after earlier exchanges above the cutoff, as
the row erases that entire region anyway.

We claim that this position is \(\LLP\) whenever playing \(m\)
from it would leave \(\WWN\). We maintain this test at \(m\)
alongside the two parity conditions. When no targets remain,
all extras have the common row \(m\), so the parity conditions
alone give \(\LLP\) by Lemma~\ref{lem:common}.

\paragraph{When the test is automatic.}
With an even number of atoms, the test holds whenever at least one
of \(A,B\) has even size among the survivors.
If one side is empty, after \(m\) the row count is odd and the
remaining targets, if any, have a common row of the opposite panel.
A row hitting a surviving target could not have been spent.
If both sides are nonempty and, say, \(A\) has even size,
the player after \(m\) takes a \(B\) panel row. This leaves an even
number of rows and just the even group in \(A\), with a common row.
Lemma~\ref{lem:common} applies in both cases. Interchange the sides
if \(B\) is even.

\paragraph{Maintaining the conditions.}
While a target remains, give the following replies.
\begin{itemize}
\item A move at \(m\) gives the respondent a win by the test.
\item After an attack at an extra composite, take a target.
After an attack at a target, take another target if one remains.
In choosing a target, take it from a side of odd size if possible.
Both count parities then change together or both stay unchanged.
Some side is even, restoring the test. If the attack removed the
last target, the previous extra count was odd. Take one extra
composite and finish with even counts and the common row \(m\).
\item After the first attack at an atom other than \(m\), take an
\(A\) panel row. It clears the central groups and \(A\).
The remaining target count in \(B\) is independent of the particular
row chosen. Use Lemma~\ref{lem:choice} to match its parity with the
remaining extra count. After a second such attack take a \(B\) panel
row, choosing an even extra count. No targets then remain.
\end{itemize}

Each continuing exchange removes two atoms or none. Distinct atoms
cannot erase one another. Each exchange using an individual extra
composite removes a distinct target, so at most \(t+1\) individual
extra deletions occur, including a possible initial one. Before the
last panel choice at most three atoms have been played since the
initial labelled row, namely two attacks and the first panel reply.
Thus the hypotheses of Lemma~\ref{lem:choice} suffice throughout.
The board is finite, so this proves the claim.

\subsection{Completing the strategy}

Table~\ref{tab:low} covers every possible first move below \(Z\).
The first two replies leave \(X\) minus one isolate, since an
unlabelled atom other than \(m\) is isolated in \(X\).

\begin{table}[htb]
\centering
\caption{Replies after any number of exchanges in \([Z,\infty)\).}
\label{tab:low}
\smallskip
\begin{tabular}{@{}ll@{}}
\hline
First move below \(Z\) & Reply \\
\hline
\(m\) & An isolate of \(X\) \\
Unlabelled atom other than \(m\) & \(m\) \\
Labelled row & \(m\) if this leaves \(\LLP\), otherwise \(2m\) \\
Target or extra composite & A responder missing it, by Lemma~\ref{lem:omit} \\
\hline
\end{tabular}
\end{table}

For a labelled attack, \(2m\) survives since its difference from
the row is strictly between 0 and \(m\).
If the reply is \(2m\), the resulting position passes the test
at \(m\), since \(m\) would itself erase \(2m\). For a composite
attack the responder lies below the composite and misses it.
One side is absent after the response, so the test again holds.
These are the two orders of play in the preceding claim. In each,
the respondent has reached \(\LLP\). All branches include \(m\)
or a labelled move, making the earlier high exchanges irrelevant.
This proves the unrestricted implication subject to the two lemmas.

\section{A responder missing a prescribed composite}\label{sec:omit}

\begin{proof}[Proof of Lemma~\ref{lem:omit}]
Choose the first copies of types 13, 14, 16 and 18 as four
\emph{guards}. They hit, respectively,
\[
          C\cup A,\qquad D\cup A,\qquad
          C\cup B,\qquad K\cup B.
\]
A guard can avoid any single target, and even any two targets
sharing a row. For two central targets choose an unused central
group. For a side and a central target choose the opposite side
and avoid that central group. Two targets on one side are avoided
together. No row hits both sides. This already deals with a target
attack.

Suppose now that an extra composite \(2m+s\) is hit by every
responder. Thus \(s-L-v\in R\) for every responder label \(v\).
For the largest one \(g\) this difference is less than \(d\), by
\(s<H\). The differences span less than \(0.2J\) by~\eqref{eq:ranges}.
They cannot all vanish. The separation of zero, the two bands and
the dense interval \([d,\infty)\) forces all differences to lie in
the same sparse band.

\paragraph{First band.}
Write \(s=2L+z\). Then \(z\in v+E\) for every responder \(v\).
Fix one representation of \(z\) as two labels.
Each label uses at most one guard coordinate, so some guard
coordinate is absent. In the representation through this guard,
its positive coordinate must cancel. The guard has its own
independent coordinate, so only its complement can do this.
Thus \(z\in T\), contrary to \(s\in R\) by~\eqref{eq:missing}.

\paragraph{Second band.}
Now \(s=3L+z\), with \(z\in v+W\) for every responder \(v\).
Comparing the fresh coordinates in~\eqref{eq:W}, either all
representations use an ordinary pair sum, or all use the same
fresh coordinate \(\xi_h\).

In the fresh case write \(z=v+\xi_h-x\) with \(x\in E\).
Take a guard whose coordinate is absent from \(v,x\). Its own
representation must subtract that very guard, giving \(z=\xi_h\).
But \(p_h\) is a responder and \(\xi_h-p_h\notin W\).

In the ordinary case fix a representation of \(z\) by three labels.
There is a guard absent from these three. In its representation
it must cancel with its complement, giving
\[
                          z=T_i+x,\qquad x\in E .
\]
The label \(x\) cannot be a guard, since otherwise \(z-x\in W\)
would equal \(T_i\). Every guard coordinate therefore has
nonpositive coefficient in \(z\). Thus \emph{each} guard must use
its own complement in its representation. In particular each
guard hits some target \(j\) with \(z-T_j\in E\).

There are at most two such targets, and if there are two they
share a row. Indeed \(T_i+x=T_j+y\) with \(i\ne j\), \(x,y\in E\),
requires the two copies of the half-coordinate at \(j\) in \(x\),
and likewise those at \(i\) in \(y\). Hence
\(x=T_j-v,\ y=T_i-v\) for the same raw row \(v\), by equality of
the subtracted coordinates and widths. For fixed \(i,x\) the
label \(x\) determines \(j\) uniquely. A guard avoiding this whole
list contradicts the preceding paragraph.
\end{proof}

\section{Obtaining opposite parities}\label{sec:choice}

We prove Lemma~\ref{lem:choice}. Fix either panel. All its rows have
the same effect on the targets. Their effects on extra composites
depend on their labels. We compare the rows of a block in pairs.
Interchanging the pairs almost preserves the counts of extra
composites hit. Restoring one omitted entry makes the comparison
exact on the sparse bands. Removing that entry again changes a
difference of counts by one.

\subsection{The count to be compared}

Write
\[
 \bandA=L+E,\qquad
 \kappa_h=2L+\xi_h-p_h,\qquad
 \bandB=(2L+W)\cup\{\kappa_h:h\text{ a block}\}.
\]
Thus \(R_0=R\cap[0,d)\) consists of zero, \(\bandA\), and all of
\(\bandB\) except the \(\kappa_h\). Call the elements of
\(\{0\}\cup\bandA\cup\bandB\) small offsets. Their ranges, in
units of \(J\), follow from~\eqref{eq:ranges}.
\begin{equation}\label{eq:bands}
\begin{aligned}
 \bandA/J &\subset (24.9,25.1),&
 \bandB/J &\subset (49.8,50.2),\\
 (\bandA+\bandB)/J &\subset (74.7,75.3),&
 d/J &=54 .
\end{aligned}
\end{equation}
Write \(z\hits s\) if \(s-z\in R\), with negative differences
excluded. An atom \(m+z\ne m\) has \(z>0\) in \(R\).
It hits the extra composite \(2m+s\) of~\eqref{eq:extra}
precisely when \(z\hits s\).
Indeed the difference is \(m+s-z\). If \(s<z\), this is below \(m\)
and cannot be zero, since an atom cannot equal a composite.

Let \(\mathcal Z\) be the list of at most four offsets of the atom
moves in Lemma~\ref{lem:choice}, the first belonging to \(\bandA\).
Before accounting for individual extra deletions, the surviving
indices are
\[
       U=\{s\in R:z\miss s\text{ for every }z\in\mathcal Z\}.
\]
All satisfy \(s<H\), since the first offset \(z\) excludes
\([d+z,\infty)\). For a panel row with offset \(i\), write
\[
                 C(i)=|\{s\in U:i\hits s\}|.
\]
Opposite parities of hits give opposite parities of survivors.

An offset \(z\) rules out a width \(w\) if \(z\in\bandA+w\).
It rules out at most one, since different widths differ by at most
8 and the elements of \(\bandA\) are at least 10 apart.
Fix one of the five widths ruled out by no member of \(\mathcal Z\).

\subsection{Four comparisons in one block}

For a block \(h\) of this width let
\[
       a=L+p_h,\qquad b=L+q_h,\qquad
       \kappa=\kappa_h,\qquad V=R_0\cup\{\kappa\}.
\]
The four offsets are \(a,a+w,b,b+w\) by~\eqref{eq:block}.
Interchanging \(p_h,q_h\)
and retaining all widths defines an involution \(\sigma\) on \(V\).
Indeed the corresponding raw rows occur in pairs of identical
incidence, so the swap exchanges their complements as well. It fixes
target sums, hence preserves the ordinary pair sums outside \(T\).
In the differences involving \(\xi_h\) it needs the restored entry
\(\kappa\). The omissions of other blocks are fixed. The short
equalities of Section~\ref{sec:labels} make the operation well-defined
even for elements with several representations.

For any single \(z>0\) in \(R\), discard at most three blocks
of the given panel and width as described below. The remaining blocks
satisfy the following tests, where \(i=a\) or \(a+w\) and
\(i'=\sigma(i)\).
\begin{enumerate}
\item[(i)] None of the four offsets equals \(z\), and
\(i\hits z\) if and only if \(i'\hits z\).
\item[(ii)] For every \(y\in V\),
\(i+y\in R\) if and only if \(i'+\sigma(y)\in R\).
Also \(z\hits i+y\) if and only if \(z\hits i'+\sigma(y)\).
\item[(iii)] For \(0\le j<w\),
\(z\hits d+a+j\) if and only if \(z\hits d+b+j\).
\item[(iv)] If \(z\in\bandA\), then \(z\hits a+\kappa\).
If \(z\notin\bandA+w\), then \(z\) hits none of
\(a+w+\kappa,\ b+\kappa,\ b+w+\kappa\).
\end{enumerate}
Only (iv) uses the width restriction. In particular, (i) will be
available later with an individual deletion index in place of \(z\).

\paragraph{Weights.}
In the block being tested give \(p_h,q_h,\xi_h\) weights
\(4,6,-20\), respectively, and all other coordinates weight zero.
Ignore widths and separate multiples of \(R_*\).
By the short equalities the weight is well-defined on all small
offsets. A label has weight \(0,\pm4\) or \(\pm6\).
An ordinary pair sum has absolute weight at most 12.
A difference with a fresh coordinate has the negative of a label
weight, with an additional \(-20\) just for this block. Consequently
every small weight is at least \(-26\), none is \(-18\), and
weight \(-20\) requires a term \(2L+\xi_h-v\) with \(v\in E\).
The omitted \(\kappa\) has weight \(-24\).

The membership part of (ii) needs no discarded blocks.
For \(y=0\) both offsets are in the first band.
For \(y\in\bandA\), membership amounts to avoiding a target sum,
which the swap preserves. For \(y\in\bandB\), both sums are at
least \(d\), even when \(y=\kappa\).

\paragraph{Case 1.}
Suppose \(z\) belongs to \(\bandA\), to \(R_0\cap\bandB\), or to
\(\bandA+\bandB\). Fix a representation of the indicated kind.
Discard blocks whose coordinates appear in it. An element of
\(\bandA\) uses at most one block, an element of \(\bandB\) at
most two, and a sum at most three. In the first-band case also
discard the block, if any, with \(z\in[a,b+w]\).
These intervals are disjoint within the family, so the cost is
at most three blocks in all. On every retained block \(z\) is
fixed by the swap and has weight zero. Its weight excludes
equality with any of the four offsets.

If \(i+y=z+v\) for \(y\in V,\ v\in R\), then \(v\) is small.
Indeed \(i+y<75.3J\) and \(z>24.9J\), so \(v<d\).
For \(z\in\bandA+\bandB\) the ranges even force \(v=0\).
We therefore compare at most four small offsets, expanding \(z\)
as two of them when necessary. Apply the swap. The only risk is
that the transformed difference \(\sigma(v)\) is \(\kappa\),
since the swap preserves \(V\). Both \(i\) and its image have
weight at least 4, so the difference has weight at least
\(4-26=-22>-24\) in both directions. This proves (ii).
For (i), \(z=i+v\) gives \(v<75.3J-24.9J<d\), even when \(z\)
is a sum. Thus we compare at most four small offsets. The transformed
difference has weight \(-4\) or \(-6\), which again excludes \(\kappa\).

For (iii) with \(z\in\bandA\), both differences
\(d+a+j-z,\ d+b+j-z\) are above all small offsets.
Only their order relative to \(d\) matters, and the interval
exclusion makes the answers equal. With \(z\) in the second band,
both differences lie strictly between the first and second bands.
With \(z\in\bandA+\bandB\) both lie strictly between zero and
the first band, by~\eqref{eq:bands}.

For (iv) the sum \(a+\kappa=3L+\xi_h\) is hit by every
\(z=L+v\in\bandA\) other than \(a\), since \(\xi_h-v\in W\).
A hit at \(b+\kappa\) or \(b+w+\kappa\) would require a small
difference of weight \(6-24=-18\), which is impossible.
A hit at \(a+w+\kappa\) would require weight \(4-24=-20\).
The difference would be \(2L+\xi_h-u\), forcing
\(z=L+u+w\in\bandA+w\). This proves all four tests in Case 1.

\paragraph{Case 2.}
Suppose \(z\ge d\) and \(z\notin\bandA+\bandB\).
Discard the block, if any, with \(z-d\in[a,b+w]\).
For \(i+y=z+v\) with \(y\in V,\ v\in R\), the ranges first
force \(y\in\bandB\) and then \(v=0\), contrary to the exclusion
on \(z\). Thus there are no hits to compare in (ii) or (iv).
For (i), \(z-i\) lies above the first band and cannot belong to
the second, since that would give \(z\in\bandA+\bandB\).
Thus \(i\hits z\) means \(z\ge d+i\). The interval exclusion
gives the same answer for all four offsets, each below \(z\).

For (iii), if a hit occurs it has the form
\begin{equation}\label{eq:witness}
        z+x=d+r+j,\qquad x\in\bandA,\quad
        r\in\{a,b\},\quad 0\le j<w .
\end{equation}
Indeed a zero difference was excluded by the interval test, and
the difference is at most \(r+j\), below the second band.
If there is a hit anywhere in this family of blocks after the
interval exclusion, fix one witness \(x',r',j'\).
Discard the at most two blocks used by \(x',r'\).
For a hit in a retained block, subtract the two instances
of~\eqref{eq:witness} to get
\[
                        r+x'+j=r'+x+j'.
\]
The two label-pair sums differ by at most 18. The swap fixes
\(r',x',j,j'\), giving a hit with \(\sigma(r)\) at the same \(j\)
using \(\sigma(x)\in\bandA\), and conversely. Without a witness
neither strip has a hit. We discarded at most three blocks.

\subsection{Counting the difference}

For each \(z\in\mathcal Z\) discard its at most three exceptional
blocks. At least
\[
                  (3t+16)-12=3(t+1)+1
\]
blocks remain. In one of them count the indices \(s=i+y\in U\)
with \(y\in V\). By (ii) the counts are equal for \(a,b\), and
equal for \(a+w,b+w\). To restrict to the actual \(y\in R_0\)
we must subtract the contribution of \(y=\kappa\).
At \(a\) this contribution was already zero, because the first
listed offset belongs to \(\bandA\). At the other three offsets
it was one by (iv), as no listed offset excludes this width.

For \(y\ge d\) the count at \(i\) is \(|U\cap[d+i,\infty)|\).
Its drop on shifting \(a\) by \(w\) equals the drop on shifting
\(b\) by \(w\). Indeed (iii) holds for each listed \(z\) and
all points of both strips are in \(R\).
Table~\ref{tab:swap} shows how the two parts combine.

\begin{table}[htb]
\centering
\caption{Counts of \(s=i+y\in U\). Write \(P,Q\) for the paired
counts using \(V\), \(D_a,D_b\) for the two initial tail counts
and \(\delta\) for their common drop. The last two rows sum to
\(C(i)\).}\label{tab:swap}
\smallskip
\begin{tabular}{@{}lcccc@{}}
\hline
Offset \(i\) & \(a\) & \(a+w\) & \(b\) & \(b+w\)\\
\hline
\(y\in V\) & \(P\) & \(Q\) & \(P\) & \(Q\)\\
\(y=\kappa\) & \(0\) & \(1\) & \(1\) & \(1\)\\
\hline
\(y\in R_0\) & \(P\) & \(Q-1\) & \(P-1\) & \(Q-1\)\\
\(y\ge d\) & \(D_a\) & \(D_a-\delta\) & \(D_b\) & \(D_b-\delta\)\\
\hline
\end{tabular}
\end{table}

In particular,
\begin{equation}\label{eq:count}
                 C(a)+C(b+w)=C(b)+C(a+w)+1 .
\end{equation}
By~\eqref{eq:count} at least one of the pairs \((a,b)\) and
\((a+w,b+w)\) has opposite hit parities. Keep one such pair in
every retained block. All these rows are unused by (i).

An individual deletion of a surviving extra composite of index \(s\)
can spoil a parity difference only if exactly one row in the pair
hits it. For \(s=0\) neither hits it. For positive \(s\in R\),
apply (i) with \(z=s\), without a new width restriction.
At most three blocks can be spoiled. Deleting an already absent
index has no effect, and individual target deletions change no
extra count. Even \(t+1\) individual extra deletions leave at least
one of the \(3(t+1)+1\) pairs. This proves Lemma~\ref{lem:choice}
and completes the proof of the winner equivalences.

\section{The exact table and its cost}\label{sec:algorithm}

We finish Theorem~\ref{thm:main} by specifying the coordinate indices,
the greedy choices of \(\alpha_j\) and the output algorithm.
The game argument allowed any increasing sequence of positive
integers below \(f(N)\) with the required short-sum property. The
following choices pin down the actual bits.

\paragraph{Indices.}
Number lists from zero in the coin, slot and row orders of
Sections~\ref{sec:coins} and~\ref{sec:finite}. Assign the distinct
triples of Table~\ref{tab:indices} the indices \(100i+5v+b\).
These are below \(N\) since \(i<4t+k+17\), and uniquely recover
the triples since \(0\le b<5\) and \(0\le v<20\). Within each
panel and width the indices of \(p_h,q_h\) increase in pairs. Consecutive
names at a fixed level differ by at least 1024, giving the
interval separation used in Section~\ref{sec:choice}.

\begin{table}[htb]
\centering
\caption{Index triples for the independent coordinates. Use
\(w=10+2j\), \(0\le j<5\), and \(s=0,1\) for panels \(A,B\),
respectively. Block numbers restart in each panel and width.
Shifting by \(w\) introduces no new name.}\label{tab:indices}
\smallskip
\begin{tabular}{@{}llcc@{}}
\hline
Coordinate & \(i\) & \(v\) & \(b\) \\
\hline
Half-value & target index & 0 & 0 \\
Participant & participant index & 0 & 1 \\
Extra \(D\) row, if present & 0 & 1 & 1 \\
Fixed row & type index & copy index & 2 \\
\(p_h,\ q_h\) & block number & \(4j+2s,\ 4j+2s+1\) & 3 \\
\(\xi_h\) & block number & \(2j+s\) & 4 \\
\hline
\end{tabular}
\end{table}

\paragraph{Greedy choices.}
Compute \(\alpha_0,\ldots,\alpha_{N-1}\) in order, including
entries whose names are unused. At step \(j\), for every ordered
pair of words of length at most 24 on \(0,\ldots,j\), write the
two sums as \(u'\alpha_j+A'\) and \(v'\alpha_j+B'\).
For \(u'>v'\) exclude the integer
\[
                  \left\lfloor
                  \frac{\max(B'-A',0)}{u'-v'}
                  \right\rfloor .
\]
For \(v'>u'\) interchange the words, and for equal counts exclude
zero. Take the least integer at least \(f(j)\) outside this list.
Even a nonintegral quotient contributes its rounded value to the
list. This convention matters for reproducing the word.
The bound in Section~\ref{sec:labels} ensures that this choice is
below \(f(j+1)\).

\paragraph{Writing the word.}
Enumerate the raw rows, their incidences and the centers. Make \(E\)
by adjoining the complements and center labels to the raw labels.
Use~\eqref{eq:W} for \(W\). By~\eqref{eq:S}, for \(0\le i<m+d\)
write a zero exactly at
\[
           i\in\{0,m\}\cup(m+L+E)\cup(m+2L+W).
\]
Write a one at every other index in the range. In particular the
last bit is one. None of these steps requires a game outcome.

\paragraph{Size and time.}
The graph input lists all vertices, including isolated ones, and
each pair of endpoints. Thus \(k=O(n+e)\) and \(N=O((n+e+1)^2)\).
Schaefer's graph encoding \cite[Appendix, p.~224]{schaefer} has an
explicit nonempty vertex list followed by endpoints. Index the list
in polynomial time and discard any loops, since a move already
deletes the chosen vertex. Send malformed strings to the zero-vertex
graph, a fixed no instance. The validity of a gap table is itself easy to check.
Check that zero belongs to the decoded set and that every sum of two
members falling inside the table belongs to it. Larger sums belong
automatically.

At step \(j\) there are at most \((j+2)^{48}\) pairs of words.
Store the previously computed names. Even scanning that prefix for
each lookup and scanning the entire list of exclusions for each
candidate costs polynomial time, since at most one more candidate
than the list length is needed. The number of raw rows is
\[
                 k+1+[k\text{ is even}]+38+40(3t+16),
\]
where brackets denote an indicator. Thus \(|E|=O((t+k)t)\).
Before removing duplicates the description of \(W\) needs at most
\(|E|^2+10(3t+16)|E|\) entries. Exhaustive scans of the finite lists
suffice for all membership and incidence tests.

For \(m=80J\), \mbox{\(O(\log(n+e+2))\)} bits suffice for each
index, counter and arithmetic result.
The exact word length is \(134J\). Substituting the quadratic
bound on \(N\) in \((4N+4)^{52}\) gives a bound of degree 104
in \(n+e+1\). Even a fresh scan of the lists for every output bit
therefore gives a polynomial-time algorithm, completing the proof
of Theorem~\ref{thm:main}. For arbitrary even \(m\ge80J\) one must
also account for the bit length of \(m\) in arithmetic and for
writing \(m+54J\) bits.

\paragraph{Cost model.}
For the canonical table use one fixed first-order program on a
vertex count and a list of indexed edges. Measure natural numbers
by their unary magnitudes, add volumes in pairs, and charge a unit
per list cell in addition to its contents. Tags come from fixed
finite sets. The input volume is
\[
           n+\sum_{(i,j)\text{ in the edge list}}(1+i+j)
              \le n+2ne .
\]
Here \(i,j<n\) and the input lists all \(n\) vertices. Thus the volume
is polynomial in the input length even for binary endpoints.
Charge each call one plus its input and output volumes
and the charges of its actual subcalls, including every iteration.
A loop's initial and successor equations determine its entire
trajectory. There is no primitive for consulting a game outcome.
The total charge bounds both the number of calls and the volume
of every datum. At each fixed type, a datum of volume \(v\) can be
written in \(O(v+1)\) bits. Each of the finitely many arithmetic,
list and record operations in the program takes polynomial bit
time in its input and output volumes. Thus a polynomial bound on
the charge implies polynomial time on an ordinary deterministic
machine. This interpretation concerns the algorithm, independently
of how a proof assistant evaluates expressions.

\begin{table}[htb]
\centering
\caption{The two graphs of Example~\ref{ex:one} at \(m=80J\).
The last column counts bits in the \emph{integer} \(c=134J\).
The gap table itself has \(c\) bits.}\label{tab:sizes}
\smallskip
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\hline
Graph & \(t\) & Blocks & Raw rows & Complements & Centers & Labels & Bits in \(c\) \\
\hline
Empty & 11 & 490 & \(2\,000\) & \(13\,897\) & 5 & \(15\,902\) & 787 \\
One vertex & 15 & 610 & \(2\,480\) & \(27\,131\) & 5 & \(29\,616\) & 806 \\
\hline
\end{tabular}
\end{table}

Table~\ref{tab:sizes} illustrates the size of the constants.
For one vertex, each panel and width uses \(3\cdot15+16=61\)
blocks. Their \(610\cdot4\) rows, the 38 fixed copies and two
participant rows give \(2\,480\) raw rows. The fifth center is
at the switch diagonal. Here \(m\) wins, whereas for the empty
graph no opening wins. Already in these two examples constructing
the full dense table would be impractical.

\section*{Concluding remarks}

There are \(m-t\) atoms, so \(\edim(S)=m-t\). A pseudo-Frobenius number is a gap
\(z\in\NN\setminus S\) with
\(z+s\in S\) for every positive \(s\in S\). The type counts these
gaps. They correspond to the maximal positive points \(z+m\) of
\(\Ap(S,m)\). Indeed \(z+m\) survives \(m\), and it has a strict
successor in the Ap\'ery set exactly when some \(z+s\) is a gap.
Conversely, subtracting \(m\) from a maximal positive point gives
such a gap. Every nonmaximal positive point lies below a target,
so there are at most \(|E|\) of them. Hence
\[
                   m-6J-1\le\stype(S)\le m-1 .
\]

On the constructed inputs it suffices to test \(m\).
Example~\ref{ex:seven} shows why even multiplicity and \(m<c<2m\)
alone do not suffice. The space complexity of deciding the winner
from a general gap table remains open.

\clearpage
\section*{Verification}

The Lean~4.36.0 formalization uses actual histories. After earlier
choices \(b\), a positive \(y\in S\) is legal exactly when
\(y-b\notin S\) for each such \(b\le y\). A proposed opening \(x\)
wins if it is legal and at every sufficiently large remaining
depth the player to move has no win from the history \([x]\).
The \(x-1\) surviving points bound the depth for this \(x\).
In Node Kayles, \(n\) moves suffice.

In \texttt{problems/034-number-chomp/formal/}, \texttt{WarpTable.lean}
defines the word and decoder. In the namespace \texttt{Chomp.Loom},
\texttt{number\_chomp} gives both winner equivalences and the length
bound for the canonical word.
For every even \(m\ge80J\), \texttt{gap\_reduction} gives the
decoded semigroup, multiplicity \(m\), conductor \(m+54J\) and both
winner equivalences. The theorem \texttt{exactShape} gives the atom
count and the bounds on the type.

In \texttt{Reduction.lean}, \texttt{Cost.encoded\_reduction}
joins the winner equivalences to a polynomial bound on the total
charge of a single program writing the canonical word.
The machine interpretation in Section~\ref{sec:algorithm},
indexing the explicit vertex list, sending malformed inputs to the
empty graph and applying Schaefer's theorem are outside Lean.
See \texttt{Statement.lean} for the claims and \texttt{README.md}
for the replay commands.
\def\releaseurl{https://github.com/troytsv/project-lemma/releases/tag/number-chomp-v1.0.1}
\par\smallskip\noindent{\footnotesize\hfill\ttfamily\href{\releaseurl}{\releaseurl}\hfill\null\par}

\paragraph{Contributions.}
Troy Valiyaparampil directed the research and set the verification standards.
OpenAI Codex developed the proofs, wrote the Lean formalization and
checking programs, ran the checks and drafted the paper.
Gemini Neon reviewed the mathematics and presentation.

\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}